\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[a4paper,textwidth=6.32in,textheight=9.65in,centering]{geometry}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Counterexamples to partition folding for Macdonald polynomials},
 pdfauthor={QIANYI YE, JIAYI GUO},pdfsubject={Algebraic combinatorics, sixth version},
 pdfkeywords={Macdonald polynomials, dual equivalence, Schur expansion, inverse descents}}
\newtheorem*{foldconjecture}{Partition-folding conjecture}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\iDes}{iDes}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\maj}{maj}
\DeclareMathOperator{\dst}{dst}
\DeclareMathOperator{\SSW}{SS}

\newcommand{\Ht}{\widetilde H}
\newcommand{\step}[1]{\xrightarrow{\,#1\,}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\title[Partition folding for Macdonald polynomials]{Counterexamples to partition folding\\ for Macdonald polynomials}
\author{QIANYI YE, JIAYI GUO}
\date{}

\begin{document}
\begin{abstract}
Assaf conjectured that certain pairs of partitions admit a bijection
on permutations that preserves inverse descent sets and sends each
generalized dual equivalence class into a single class. We disprove
the conjecture for the fold from $(4,1,1)$ to $(4,2)$. Two inverse
descent sets occur in one class for $(4,1,1)$. We construct invariants
showing that no class for $(4,2)$ or $(5,1)$ realizes both sets.
This rules out even noninjective maps with the two properties.
We also disprove Assaf's proposed Schur expansion for the modified
Macdonald polynomial indexed by $(m,2,1^r)$ for all $m\ge4$ and $r\ge2$.
At $q=0$, the coefficient of $s_{(m-1,3,1^r)}t^N$, where
$N=\binom{r+2}{2}+1$, is $1$ in the proposed expansion and $0$ in
the modified Macdonald polynomial.
\end{abstract}
\maketitle

\section{Introduction}

For a partition $\rho$ of $n$, the formula of Haglund, Haiman and Loehr
\cite{HHL} gives the expansion
\begin{equation}\label{eq:fund}
 \Ht_\rho(X;q,t)=\sum_{w\in S_n}
 q^{\inv_\rho(w)}t^{\maj_\rho(w)}F_{n,\iDes(w)}(X)
\end{equation}
of the modified Macdonald polynomial in Gessel's fundamental quasisymmetric
functions. Here $\iDes(w)=\{1\le i<n:w^{-1}(i)>w^{-1}(i+1)\}$.
Assaf's generalized dual equivalence involutions preserve the two exponents
in \eqref{eq:fund} \cite[Proposition~12]{Fold}. One can therefore ask whether the fundamental functions
in each class sum to a Schur-positive function \cite{DE,Fold}.

Assaf proposed to obtain the classes for one partition by merging classes
for another. For a single column, each class contributes one Schur
function \cite[Theorem~7]{Fold}. Under a bijection preserving inverse descent
sets and sending each initial class into a single final class, the image
of any representative determines the weight of that Schur summand.

Write $\sim_\rho$ for generalized dual equivalence of shape $\rho$.
We restate the bijection assertion of Assaf's conjecture, numbered~5.5
in the \href{https://arxiv.org/abs/1703.07457v1}{preprint} of \cite{Fold}.
We take $k\ge2$ so that the preceding part is defined.

\pdfbookmark[2]{Partition folding (Assaf, Conjecture 24)}{foldCQ}
\begin{foldconjecture}[{Assaf \cite[Conjecture~24]{Fold}}]
Let
\[
 \alpha=(\alpha_1,\ldots,\alpha_k,1^\ell),\qquad
 \beta=(\alpha_1,\ldots,\alpha_{k-1},\alpha_k+1,1^{\ell-1})
\]
be partitions of $n$ with $k\ge2$, $\ell>0$ and
$\alpha_{k-1}>\alpha_k\ge1$. There exists a bijection
$\varphi:S_n\to S_n$ such that, for all $u,v,w\in S_n$,
\begin{equation}\label{eq:fold}
 \iDes(\varphi(w))=\iDes(w),\qquad
 u\sim_\alpha v\ \Longrightarrow\ \varphi(u)\sim_\beta\varphi(v).
\end{equation}
\end{foldconjecture}

We call $\alpha\to\beta$ a \emph{fold}. Assaf introduces
the conjecture as ``the following strengthening of Conjecture 13, which
has been tested on computer for partitions up to size $11$''
\cite[p.~18]{Fold}. The source does not specify which condition was tested.
The choice $k=2$, $\alpha_1=4$ and
$\alpha_2=\ell=1$ gives the fold $(4,1,1)\to(4,2)$. We also
consider the first-row step $(4,1,1)\to(5,1)$ for hooks in
\cite[Theorem~18]{Fold}.

\pdfbookmark[2]{Theorem 1.1. Counterexample to partition folding}{foldResult}
\begin{theorem}[Counterexample to partition folding]\label{thm:fold}
Let $\mu=(4,1,1)$, $\nu=(4,2)$ and $\eta=(5,1)$.
For $\alpha=\mu$ and either $\beta=\nu$ or $\beta=\eta$, no map
$S_6\to S_6$ satisfies \eqref{eq:fold}. For $\beta=\nu$, no injection
satisfies even the implication in \eqref{eq:fold}.
\end{theorem}

The case $\beta=\nu$ disproves Assaf's Conjecture~24.
The two permutations $162534$ and $362154$ are $\mu$-equivalent.
Their inverse descent sets are $\{4,5\}$ and $\{1,2,4,5\}$.
For $\nu$ we count inversions in related pairs of cells, adding one
when both columns of height two have a descent. For $\eta$ we use
the relative order of four entries to refine the inversion number
of the bottom row. The two invariants prove the first assertion of
Theorem~\ref{thm:fold} without enumerating the classes. For the last
assertion we compute the class sizes in $S_6$.

Allowing the first-row steps for hooks gives a unique path of shapes
from $(1^n)$ to any partition. Indeed, to recover the predecessor of
a noncolumn, shorten its last part greater than one and append a one.
This determines the shapes alone. If bijections satisfying
\eqref{eq:fold} existed at every step, we could reindex
\eqref{eq:fund} by their composite and group the terms over the
ordinary classes of the column. This gives equation~(19)
of \cite{Fold}, numbered (5.4) in the preprint.

The failure of the conjecture leaves open whether the specific
composite in Assaf's Corollary~23 gives the correct Schur coefficients. Write $\mathcal B_\rho(X;q,t)$ for the right-hand
side of \cite[Corollary~23, (18)]{Fold}, recalled in
\eqref{eq:proposed} below. All maps and their order of composition
follow the published version.

\pdfbookmark[2]{Theorem 1.2. Counterexamples to Corollary 23}{formulaResult}
\begin{theorem}[Counterexamples to Assaf's Corollary~23]\label{thm:formula}
Let $m\ge4$, $r\ge2$, and put
\[
 \rho=(m,2,1^r),\qquad \lambda=(m-1,3,1^r),\qquad N=\binom{r+2}{2}+1.
\]
Then
\[
 [t^N]\Ht_\rho(X;0,t)=s_\rho(X),\qquad
 [s_\lambda t^N]\mathcal B_\rho(X;0,t)=1.
\]
Thus the coefficient of $s_\lambda t^N$ at $q=0$ is $0$ in
$\Ht_\rho$ and $1$ in $\mathcal B_\rho$.
\end{theorem}

At $q=0$, Roberts \cite[Corollary~4.1]{Roberts} gives a Schur expansion
in terms of Yamanouchi words for partitions avoiding $(3,3,3)$, including
all the shapes $\rho$ above. Vetter \cite[Theorem~4.1.2]{Vetter}
gives a tableau formula for these augmented hooks with both parameters.
He also records Assaf's formula in \cite[Theorem~3.3.10]{Vetter}.
In Assaf's formula the statistics are taken
after applying a sequence of bijections to standardized words. We exhibit
a word of weight $\lambda$ which these bijections send to the reading
word of a standard tableau of shape $\rho$. Its contribution accounts for
the discrepancy in Theorem~\ref{thm:formula}.

\section{Two inverse descent sets}

We use French diagrams and read the rows from top to bottom, from left
to right in each row. Call two positions \emph{related} if they are in
the same row, or in consecutive rows with the lower cell weakly to the
left of the upper cell. These are the potential inversion and descent
pairs of \cite{Fold}.

For $1<i<n$, consider the positions $p<q<s$ occupied by $i-1,i,i+1$.
By \cite[Definition~11, (11)]{Fold}, $D_i^\rho$ fixes $w$ if $w_q=i$.
Otherwise the move is twisted
if the position of $i$ is related to both other positions, and ordinary
in all other cases. The two relations may be of different types.
For instance, in \cite[Figure~6, right]{Fold}, the $7$ in $593687124$
lies just below $6$ and one row below and to the left of $8$, and
$D_7^{(4,2,2,1)}$ is twisted. In relative order the
moves on the three letters are
\begin{equation}\label{eq:moves}
\begin{array}{c@{\qquad}c@{\qquad}c}
 \text{ordinary}&213\longleftrightarrow312&231\longleftrightarrow132\\
 \text{twisted}&213\longleftrightarrow132&231\longleftrightarrow312 .
\end{array}
\end{equation}
All other letters stay fixed. The involutions $D_i^\rho$ generate
$\sim_\rho$. For a nontrivial move it suffices to test whether $p$ and
$s$ are related. Indeed, $i$ is at an end, and if the end positions
are related, every intervening position is related to both of them.

For the three shapes under consideration the reading positions are
\[
 \mu:\ \begin{matrix}1&&&\\2&&&\\3&4&5&6\end{matrix}
 \qquad
 \nu:\ \begin{matrix}1&2&&\\3&4&5&6\end{matrix}
 \qquad
 \eta:\ \begin{matrix}1&&&&\\2&3&4&5&6\end{matrix}.
\]
In either hook, a nontrivial move is twisted precisely when the three
positions are in the bottom row. For $\nu$, the twisted triples are the
bottom-row triples together with $(1,2,3)$ and $(2,3,4)$.

Put $I=\{4,5\}$ and $J=\{1,2,4,5\}$. The following path joins a word
with inverse descent set $I$ to one with inverse descent set $J$.
Each arrow is labelled by the index of $D_i^\mu$.
\begin{equation}\label{eq:path}
\begin{aligned}
162534&\step{4}162453\step{3}163254\step{2}263154\step{4}264135\\
264135&\step{2}364125\step{5}354126\step{4}453126\step{2}452316\\
452316&\step{3}352416\step{5}362415\step{3}462315\step{2}463125\\
463125&\step{4}563124\step{3}562143\step{5}462153\step{3}362154 .
\end{aligned}
\end{equation}
For instance, the first move twists the subword $534$ to $453$.

Write $[P]$ for the indicator of $P$ and $\inv$ for the ordinary
inversion number. For $w=abcdef$ set
\[
 A=[a>c],\qquad B=[b>d],\qquad
 T=[a>b]+[b>c]+A+B+\inv(cdef).
\]
Thus $T$ counts inversions in related pairs for $\nu$.
As Roberts \cite[p.~15]{Roberts} notes, the moves preserve the set of
descent cells and the inversion statistic. Here $A$ and $B$ indicate
the two possible descents. There are $T-A-B$ attacking
inversions, and the arm correction is $A$, so
$T=\inv_\nu(w)+2A+B$. We give a direct proof of the invariance.
\begin{lemma}\label{lem:inv}
The three statistics $A,B,T$ are constant on every $\nu$-class.
\end{lemma}
\begin{proof}
An ordinary move interchanges consecutive values in unrelated positions.
It preserves all comparisons in related pairs. A twist acts on three
pairwise related positions. Since their values are consecutive, no
comparison with an outside value changes. Both twists in \eqref{eq:moves}
preserve the inversion number of the triple and the comparison of its
two end values. Whenever a twist involves both positions $1,3$, these
are its ends, since the only such triple is $(1,2,3)$. The same holds
for positions $2,4$ in $(2,3,4)$. This proves the assertion.
\end{proof}

The statistic $T$ alone does not separate $I$ and $J$.
For example, the words $126534$ and $362154$ have inverse descent sets $I$ and
$J$, respectively. Both have $T=5$, but only the second has $AB=1$.

\begin{lemma}\label{lem:sep}
Put $L=T+AB$. Then
\[
 \iDes(w)=I\ \Longrightarrow\ L(w)\le5,\qquad
 \iDes(w)=J\ \Longrightarrow\ L(w)\ge6.
\]
\end{lemma}
\begin{proof}
If $\iDes(w)=I$, then $w=u4$ with $u$ a shuffle of $123$ and
$65$, since both $3$ and $5$ precede $4$. Only $6$ and $5$ can start an inversion. The numbers of related
pairs starting in the six positions are $2,2,3,2,1,0$, respectively,
so $T\le5$. If $A=B=1$, the first letter must be $6$ and the second
must be $5$. Then $w=651234$ and $T=4$.

If $\iDes(w)=J$, then $w$ is a shuffle of $321$ and $654$, with $3$
preceding $4$. Write
\[
 H=L-\inv(cdef)=[a>b]+[b>c]+A+B+AB.
\]
For $ab=65$ we have $H=5$, and $321$ is a subsequence of $cdef$.
For $ab=32$, let $j$ be the number of letters preceding $1$ in
$cdef$. Then $\inv(cdef)=3+j$ and $H=1+\max(2-j,0)$.
Thus $L=4+\max(j,2)\ge6$.

It remains to consider $ab=36$ and $ab=63$. Now $cdef$ is a shuffle
of $21$ and $54$. With $x=[c<3]$ and $y=[d<3]$, the values of $H$
are $2+2x$ and $2+x+2y$, respectively. The following lower bounds suffice.
\[
\begin{array}{c@{\qquad}ccc}
 \text{Prefix of }cdef & 5 & 25 & 21\\
 \midrule
 H & \ge2 & \ge3 & \ge4\\
 \inv(cdef) & \ge4 & \ge3 & \ge2
\end{array}
\]
Indeed, besides the inversions $21$ and $54$, the letter $5$ contributes
one inversion for each of $2$ and $1$ to its right. Thus $L\ge6$ in
each case.
\end{proof}

For the hook $\eta$, define the following statistics on $w=abcdef$.
\[
 G=[c<\min(a,f)\ \text{and}\ \max(a,f)<b],\qquad
 M=\inv(bcdef)+3[a>b]-[b>f]+2G.
\]

\begin{lemma}\label{lem:hook}
Both $G$ and $M$ are constant on every $\eta$-class. Moreover,
\[
 \iDes(w)=I\ \Longrightarrow\ M(w)\le6,\qquad
 \iDes(w)=J\ \Longrightarrow\ M(w)\ge7.
\]
\end{lemma}
\begin{proof}
An ordinary move exchanges $a$ with $a\pm1$ in one of the last
four positions. Hence all comparisons within the bottom row
and the comparison of $a$ with $b$ are preserved. A twist acts entirely
in the bottom row and preserves its inversion number. It preserves
$[b>f]$ since $b$ and $f$, if both involved, are the two ends of
the triple. It also preserves $[a>b]$, as $a$ lies outside the three
consecutive values.

Suppose $G=1$, so that $c<a<b$ and $c<f<b$. Exchanging $a$ and $f$
preserves both inequalities. An ordinary move
can destroy these inequalities only by exchanging $a$ and $c$.
The three positions would then be the first three, with consecutive
values $c<a<b$, leaving no room for $f$ between $c$ and $b$.
Under a twist, only the inequality $c<f$ can fail. To reverse $c<f$, the twist must involve
both $c$ and $f$ without having them as its ends. The triple must
therefore be $b,c,f$. Its consecutive values $c<f<b$ leave no room for
$a$ between $c$ and $b$. Thus every move preserves $G=1$, and involutivity
proves the invariance of $G$ and hence of $M$.

Use the shuffle descriptions in Lemma~\ref{lem:sep}. If $\iDes(w)=I$, the
first letter is $1$ or $6$, so $G=0$, and the last letter is $4$.
For the prefixes $12,16,61,65$ the bottom row has at most $5,7,3,4$
inversions, respectively, since only $5$ and $6$ can start an
inversion. Substitution gives $M\le6$.

Now let $\iDes(w)=J$. Suppose first that $w$ starts with $6$ or with $32$.
Then $a>b$ and the bottom row is a shuffle of two decreasing words
of lengths three and two, with all entries of one smaller than all
entries of the other. This gives at least four inversions. Equality
forces all the smaller entries to come first, so $b<f$. In either
case $\inv(bcdef)-[b>f]\ge4$, giving $M\ge7$.

The only remaining prefix is $36$. Now $cdef$ is a shuffle of
$21$ and $54$. Let $h$ count the pairs in which a letter of $54$
precedes a letter of $21$. Then $M=5+h+2G$. If $h<2$, neither
$c=5$ nor $f=1$ is possible, so $c=2$ and $f=4$. This gives $G=1$.
Thus $M\ge7$ in all cases.
\end{proof}

\pdfbookmark[2]{Proof of Theorem 1.1}{foldProof}
\begin{proof}[Proof of Theorem~\ref{thm:fold}]
The images of the endpoints of \eqref{eq:path} under a map satisfying
\eqref{eq:fold} must lie in a single target class and have inverse
descent sets $I$ and $J$. Lemmas~\ref{lem:inv} and~\ref{lem:sep} rule
this out for $\nu$, and Lemma~\ref{lem:hook} rules it out for $\eta$.

To rule out injections preserving equivalence alone, we count the
classes of each size $d$ for $\mu$ and $\nu$.
\[
\begin{array}{c@{\quad}*{10}{r}}
\toprule
d&1&5&9&10&14&16&19&26&37&47\\
\midrule
\mu&2&14&12&14&4&10&2&2&0&2\\
\nu&2&14&12&14&4&8&2&4&2&0\\
\bottomrule
\end{array}
\]
For each of $\rho=\mu,\nu$,
start with $V=S_6$ and all counters $h_d=0$. While $V$ is nonempty,
take $C=\{\min V\}$ in lexicographic order and repeat
\[
 C\ \gets\ C\cup\{D_i^\rho(w):w\in C,\ 2\le i\le 5\}
\]
until $C$ stops growing. For each $w,i$, let $p<q<s$ be the positions of
$i-1,i,i+1$. Skip the move if $w_q=i$. Otherwise use the twisted
row of \eqref{eq:moves} if $p\ge3$
or if $\rho=\nu$ and $s=p+2$, and the ordinary row in all other
cases. Increment $h_{|C|}$ and remove $C$ from $V$. At stabilization
every word in $C$ is reachable from the seed and $C$ is closed under
all generators. Thus each pass removes exactly one class, giving the
table. A $\mu$-class of size $47$ cannot inject into any $\nu$-class,
whose size is at most $37$.
\end{proof}

Assaf \cite[Figure~14]{Fold} observed a size obstruction for two
intermediate diagrams in a proposed factorization of the step
$(3,2,1)\to(3,3)$. Here the obstruction occurs at the partition
endpoints of the fold itself. Theorem~\ref{thm:fold} concerns the
relation between two shapes and does not contradict the conjecture
on Schur positivity of the individual classes \cite[Conjecture~13]{Fold}.

Appendix~\ref{app:folds} summarizes the $128$ folds with $k\ge2$ and
$n\le11$. For $71$ of them, some source class realizes inverse descent
sets that occur together in no target class. For the remaining $57$
folds, this test alone does not decide whether a bijection exists.

\newpage
\pdfbookmark[2]{Fixed spacers and Assaf's Conjecture 5.7}{spacers}
\begin{remark}[Fixed spacers]
Assaf \cite[Conjecture~5.7]{Major} asks for bijections that, among
other properties, send each $(k-1)$-equivalence class into a single
$k$-equivalence class. Consider the version with fixed spacers
\cite[\S2, Proposition~3.1(i)]{Major}. Take both domain and codomain
to consist of the words $ab\varnothing\varnothing cdef$ with $abcdef\in S_6$.
By \cite[(21), Definition~5.1]{Major}, a nontrivial move on positions
$p<q<s$ is twisted if and only if $s-p\le k$, where the positions
are counted before deleting the spacers. For $k=3$ these triples
are precisely those in $cdef$. For $k=4$ the only additional triples
are $abc$ and $bcd$. Thus deletion of the spacers identifies
$3$- and $4$-equivalence with $\sim_\mu$ and $\sim_\nu$, respectively.
A $47$-element class for $\mu$ cannot inject into any class
for $\nu$, all of which have at most $37$ elements. Thus the fixed-spacer
version fails for $k=4$. This argument does not address
permutations without spacers.
\end{remark}

\section{The folding maps and the Schur coefficients}

We recall the maps of \cite{Fold}. For a nonempty word $z$ of distinct letters and
a pivot $x$ outside $z$, cut $z$ before each letter on the same side of $x$
as $z_1$. Move each block's first letter to its end to obtain $\gamma_x(z)$. Set
\[
 \phi_k(w)=w_1\cdots w_k\gamma_{w_k}(w_{k+1}\cdots w_n)
 \qquad (1\le k<n).
\]
For $1\le k\le n-2$, write $\sigma_{(k,2)}$ for the interchange of $w_{k+1},w_{k+2}$ if
$w_k$ lies strictly between them, with no change otherwise.
For $2\le c\le n-2$, put $u=\sigma_{(c,2)}(w)$ and
$v=\sigma_{(c-1,2)}(u)$. Equation~(17) of \cite{Fold} specializes to
\begin{equation}\label{eq:pair}
 \phi_{(c,0)}(w)=
 \begin{cases}
 \phi_{c+1}(v) & \text{if }v_{c+1}\ne u_{c+1}\text{ and some }u_j,\ j\ge c+2,\\[-2pt]
               & \quad\text{lies strictly between }u_c\text{ and }u_{c+1},\\
 v             & \text{otherwise}.
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:bij}
The maps $\phi_k$ and $\phi_{(c,0)}$ are bijections preserving $\iDes$.
\end{lemma}
\begin{proof}
To undo $\gamma_x$, cut after every letter on the same side of $x$
as the last letter of the output, then rotate each block one step to
the right. The letters crossed by a moving letter are on the opposite
side of $x$, so no consecutive values cross. Each $\sigma_{(k,2)}$
is an involution with the same order property.

In \eqref{eq:pair} the second interchange occurs precisely when
$v_{c-1}$ lies between $v_c$ and $v_{c+1}$. The remaining test asks
whether the suffix after $v_{c+1}$ contains a letter between $v_c$
and $v_{c+1}$. Both tests can be read from the output since
$\phi_{c+1}$ only reorders this suffix. Thus we can undo the optional
factor and then the two interchanges in reverse order.
\end{proof}

\pdfbookmark[2]{Proposition 3.2. Assaf's Theorems 18 and 22}{localResults}
\begin{proposition}\label{prop:maps}
On $S_6$ the maps $\phi_2$ and $\phi_{(2,0)}$ fail the class implications
of Theorems~18 and~22 of \cite{Fold}, respectively.
\end{proposition}
\begin{proof}
Both assertions follow from Theorem~\ref{thm:fold} and
Lemma~\ref{lem:bij}. Each failure can also be seen on a single move. For the hook step from $\mu$ to $\eta$ we have
\[
 D_5^\mu(342165)=352164,\qquad
 \phi_2(342165)=342651,\quad \phi_2(352164)=352614.
\]
The suffix blocks are $2\mid165$ and $2\mid16\mid4$, respectively.
The first image has $G=0$ and the second $G=1$, so they lie in
different $\eta$-classes by Lemma~\ref{lem:hook}.

For the step from $\mu$ to $\nu$, take $(a,b)=(2,0)$ in
\cite[Theorem~22]{Fold}, so $n-2b-a=4>2$. We have $D_4^\mu(213546)=214356$.
In \eqref{eq:pair} the first interchange fixes both words, and the
second gives $231546$ and $241356$. The suffix $546$ contains no
letter between $1$ and $3$, whereas $356$ contains $3$ between $1$
and $4$. In the latter case $\gamma_1$ fixes $356$. Since
$\maj_\nu(abcdef)=[a>c]+[b>d]$, we obtain
\[
\begin{array}{ll}
 \phi_{(2,0)}(213546)=231546, & \maj_\nu(231546)=1,\\
 \phi_{(2,0)}(214356)=241356, & \maj_\nu(241356)=2.
\end{array}
\]
The images lie in different $\nu$-classes by Lemma~\ref{lem:inv}.
\end{proof}

\pagebreak
\pdfbookmark[2]{A counterexample to Assaf's Lemma 17}{lemmaSeventeen}
\begin{remark}
The hook invariant also gives a counterexample to \cite[Lemma~17]{Fold}.
Take $n=6$, $k=1$, $j=4$, $i=5$ and $x=6$. In $u=435126$ the entries
in positions $k+1,j,i,i+1$ are $3,1,2,x$. Replacing them by $1,3,x,2$
gives $v=415362$. The lemma asserts that $u\sim_\eta v$.
Let $C$ replace each letter $z$ by $7-z$. Complementation fixes
the position of the middle rank and exchanges the outer ranks.
By \eqref{eq:moves} it leaves the choice of move and its action on
positions unchanged. Thus $C D_h^\eta=D_{7-h}^\eta C$ for $2\le h\le5$,
so $G\circ C$ is constant on $\eta$-classes by Lemma~\ref{lem:hook}. Yet
\[
 G(Cu)=G(342651)=0,\qquad G(Cv)=G(362415)=1.
\]

This pair also refutes the equality asserted in the same-block case
of the proof of \cite[Theorem~18, p.~14]{Fold}. Take $U=425613$ and
$V=D_2^\mu(U)=435612$. The suffix blocks for $\phi_2$ are
$5\mid61\mid3$ and $5\mid612$, respectively. Thus $1$ and $2$ lie in
the same block for $V$, but $D_2^\eta(\phi_2(U))=D_2^\eta(425163)=v$
and $\phi_2(V)=u$ lie in different $\eta$-classes.
\end{remark}

\subsection*{The hook expansion}
Although the class implication fails by
Proposition~\ref{prop:maps}, the hook expansion
\cite[Corollary~19]{Fold} holds. We give a direct proof.
For $w\in S_n$, cut the list
$1,\ldots,n$ after the members of $\iDes(w)$, and in $w$ replace each
letter by the index of its block, starting at $1$. The resulting word
is $\dst(w)$. Let $\SSW(\tau)$ be the set of $w\in S_n$ for which
$\dst(w)$ has content $\tau$ and the content of every suffix is a
partition. These are the super-standard permutations of weight $\tau$.

For $\xi=(n-k,1^k)$, $0\le k<n$, let
$\Phi_\xi=\phi_{k+1}\circ\cdots\circ\phi_{n-1}$, taking the empty
composite to be the identity.
The block count of Kim, Lee and Oh \cite[\S 7]{KLO} gives
\[
 q^{\inv_\xi(\Phi_\xi(w))}t^{\maj_\xi(\Phi_\xi(w))}
 =\prod_{\substack{1\le i\le k\\ w_i>w_{i+1}}}t^i
  \prod_{\substack{k<i<n\\ w_i>w_{i+1}}}q^{n-i}.
\]
Indeed, when applying $\phi_i$, let $x=w_i$ and write $z$ for the
current suffix after $x$. Earlier factors have left the first $i+1$
letters unchanged. If $x>w_{i+1}$, each block of $z$ starts with
a letter smaller than $x$ followed by letters larger than $x$.
Prepending $x$ adds one inversion per block, and rotating the
blocks adds one per remaining letter. Hence
$\inv(x\gamma_x(z))-\inv(z)=n-i$. If $x<w_{i+1}$, each letter
smaller than $x$ gains one inversion with $x$ and loses one with
the head of its block. The difference is then zero. Summing from
$i=n-1$ down to $k+1$ gives the bottom-row inversion number.
The first $k+1$ letters are unchanged, giving the stated column
major index. In a hook every descent has arm zero and there are
no attacking pairs in distinct rows.

Ordinary moves exchange consecutive values in nonadjacent positions,
preserving adjacent comparisons. The displayed weight is therefore
constant on ordinary dual equivalence classes. Reindex \eqref{eq:fund}
by $\Phi_\xi$, which preserves $\iDes$ by Lemma~\ref{lem:bij}, and
group by ordinary classes. Each class contributes the Schur function
indexed by the weight of its unique super-standard representative
\cite[Theorem~7]{Fold}, giving the hook expansion.

\subsection*{Augmented hooks}
For $\rho=(m,2,1^r)$ as in Theorem~\ref{thm:formula}, put
$n=m+r+2$. The parameters in \cite[Corollary~23]{Fold} are $a=r$ and
$b=1$. In particular $a\ge2$ and $n-2b-a=m>2$, as required there.
The composite reduces to
\begin{equation}\label{eq:composite}
 \varphi_\rho=\phi_{(r+2,0)}\circ\phi_{r+3}\circ\cdots\circ\phi_{n-1}.
\end{equation}
Here we use the suffix condition in \eqref{eq:pair} and the initial
pair of indices $(a+2,b-1)$ in \cite[Corollary~23]{Fold}.
The preprint omits the suffix condition in (5.2) and gives
$(a+2,b-2)$ as the first pair in Corollary~5.4.
The published expansion is
\begin{equation}\label{eq:proposed}
 \mathcal B_\rho(X;q,t)=\sum_{\tau\vdash n}s_\tau(X)
 \sum_{w\in\SSW(\tau)}
 q^{\inv_\rho(\varphi_\rho(w))}t^{\maj_\rho(\varphi_\rho(w))}.
\end{equation}

\begin{lemma}\label{lem:top}
Let $w\in S_n$ fill the diagram of $\rho$ in reading order.
Then $\maj_\rho(w)\le N$.
Equality together with $\inv_\rho(w)=0$ holds precisely for the
reading words of standard Young tableaux of shape $\rho$.
\end{lemma}
\begin{proof}
A descent is a cell whose entry exceeds the entry immediately below.
Its contribution to $\maj_\rho$ is one plus the number of cells above
it in its column. The two nonsingleton columns contribute at most
$1+\cdots+(r+1)$ and $1$, respectively. Equality in the sum requires
every column to increase strictly from bottom to top.

Write $h,k$ for the entries in the row of length two and
$b_1,\ldots,b_m$ for the bottom row. The inversion statistic counts
row inversions and inversions from a cell to a cell strictly to its
left in the next row below, then subtracts the number of cells to the
right of each descent in its row. At equality in the major index bound
this gives
\[
 \inv_\rho(w)=\inv(b_1\cdots b_m)+[h>k]+[k>b_1]-1.
\]
Indeed the only possible cross-row inversion is $(k,b_1)$ and the
descent at $h$ has one cell to its right. Since $h>b_1$, at least
one of the two indicators is $1$. Thus $\inv_\rho(w)=0$ forces
$b_1<\cdots<b_m$. Now $k>b_2>b_1$, so the remaining condition is
$h<k$. Conversely, these row and column inequalities give both
required statistics.
\end{proof}

\pdfbookmark[2]{Proof of Theorem 1.2}{formulaProof}
\begin{proof}[Proof of Theorem~\ref{thm:formula}]
By \eqref{eq:fund} and Lemma~\ref{lem:top}, the coefficient of $q^0t^N$
in $\Ht_\rho$ is the sum of $F_{n,\iDes(w)}$ over the reading words
$w$ of standard Young tableaux of shape $\rho$. This is $s_\rho$ by
the fundamental expansion of the Schur function \cite[Definition~2]{Fold}.

Let $P=n\cdots(m+3)$ be decreasing and $R=2\cdots(m-1)$
increasing. Parentheses enclose single letters. Consider
\[
 w=P\,m\,1\,(m+1)\,(m+2)\,R.
\]
We have
\begin{equation}\label{eq:desc}
 \iDes(w)=\{m-1\}\cup\{m+2,\ldots,n-1\},\qquad
 \dst(w)=(r+2)(r+1)\cdots3\,2\,1\,2\,2\,1^{m-2}.
\end{equation}
The initial decreasing string runs from $r+2$ down to $3$ (it is $43$
when $r=2$), and $1^{m-2}$ denotes a string of ones. At least two ones follow the last two copies of $2$, and there
are $m-1\ge3$ ones in total. Each letter $j\ge3$ has a $j-1$ to its right. Thus every
suffix has partition content and $w\in\SSW(\lambda)$.

In \eqref{eq:composite} each $\phi_k$ with $k\ge r+4$ fixes $w$,
since its suffix lies entirely on one side of its pivot. At
$k=r+3$ the pivot is $m+1$. Only $m+2$ in the suffix exceeds it, so the entire
suffix $(m+2)\,R$ is a single block. Hence
\[
 \phi_{r+3}(w)=P\,m\,1\,(m+1)\,R\,(m+2).
\]
In \eqref{eq:pair} take $c=r+2$. The first interchange does nothing,
as $1$ is smaller than both $m+1$ and $2$. The second interchanges $1$
and $m+1$ about $m$. The letter $2$ triggers the last factor,
which acts trivially since its pivot is now $1$. This gives the
standard tableau word of shape $\rho$
\[
 \varphi_\rho(w)=P\,m\,(m+1)\,1\,R\,(m+2).
\]

It remains to show uniqueness. Every word in $\SSW(\lambda)$ has the
inverse descent set in \eqref{eq:desc}, and $\varphi_\rho$
preserves this set by Lemma~\ref{lem:bij}. In a standard tableau an
inverse descent $i$ means that $i+1$ is in a higher row than $i$.
Thus $1,\ldots,m-1$ must begin the bottom row, and $m$ must begin
the second row. Neither $m+1$ nor $m+2$ can move to a higher row
than its predecessor. If $m+1$ filled the last bottom cell, $m+2$
would have to lie in a higher row, contrary to \eqref{eq:desc}. Thus
$m+1$ finishes the second row and $m+2$ finishes the bottom row. The
remaining entries fill the first column in increasing order. This
forces the displayed image. Injectivity of $\varphi_\rho$ now gives
the asserted coefficient in \eqref{eq:proposed}.
\end{proof}

\pdfbookmark[2]{Triangularity at q = 0}{triangularity}
\begin{remark}
Triangularity also rules out $s_\lambda$ at every degree in $t$ when $q=0$.
By \cite[(T1)]{HHL}, only Schur functions indexed by partitions dominating
$\rho$ occur in $\Ht_\rho[X(1-q);q,t]$. Since $\lambda_1=m-1<m=\rho_1$,
the coefficient of $s_\lambda$ vanishes. The filling formula
\cite[Theorem~2.2]{HHL} ensures regularity at $q=0$. On each power sum the
substitution $p_d[X(1-q)]=(1-q^d)p_d[X]$ becomes the identity there. Hence
$[s_\lambda]\Ht_\rho(X;0,t)=0$.
\end{remark}

\newpage
\subsection*{An eight-cell example}
Take $\rho=(4,2,1,1)$ and $\lambda=(3,3,1,1)$, so $N=7$.
One can check the zero coefficient of $q^0t^7s_\lambda$ directly in
Vetter's tableau formula \cite[Theorem~4.1.2]{Vetter}. With $k=5$
in his (4.1)--(4.3), write $\chi_i$ for the indicator that $i+1$
lies in a higher row than $i$ in a standard tableau of shape $\lambda$.
The weight is $q^a t^b$, where
\[
 a=\sum_{i=1}^4 i\chi_i-3\varepsilon,\qquad
 b=3\chi_5+2\chi_6+\chi_7+\varepsilon,\qquad
 \varepsilon\in\{0,1\}.
\]
Degree $7$ in $t$ forces $\chi_5=\chi_6=\chi_7=\varepsilon=1$.
Thus the entries $5,6,7,8$ occupy distinct rows in order
from bottom to top. Each is the last entry of its row, since
all larger entries lie above it. In particular $\chi_4=0$, and $1,2,3,4$ fill a square. Its two
standard fillings give $\{i\le4:\chi_i=1\}=\{2\}$ or $\{1,3\}$.
The sum in the first exponent is $2$ or $4$, never $3$.
This check uses only the range of the correction $\varepsilon$.

\subsection*{A monomial coefficient}
For the same $\rho=(4,2,1,1)$ we give a second check using fillings
with repeated entries. Consider the monomial $x_1^3x_2^3x_3x_4$. The filling formula of Haglund, Haiman and Loehr \cite{HHL} gives
\[
 [q^0t^7x_1^3x_2^3x_3x_4]\Ht_\rho(X;q,t)=1.
\]
Indeed, this coefficient counts fillings of content $(3,3,1,1)$
with $(\inv_\rho,\maj_\rho)=(0,7)$, using strict comparisons for
descents and inversions. Write the rows from top to bottom as
$a$, $b$, $cd$, $efgh$. Maximal major index forces the first column
to read $4321$ and $d>f$. This leaves $1,1,2,2$, so $d=2$ and $f=1$. Now
\[
 \inv_\rho=\inv(efgh)+[c>d]+[d>e]-[c>e]=\inv(efgh).
\]
Thus $g=1$ and $h=2$, giving the unique word $43221112$.

On the proposed side the following two terms of \eqref{eq:proposed}
each contribute at least one to the same coefficient.
\[
\begin{array}{ccccc}
\toprule
 u & \dst(u) & \tau & \varphi_\rho(u) & \text{Tableau word of shape }\tau\\
\midrule
87415623 & 43212211 & (3,3,1,1) & 87451236 & 43222111\\
87516234 & 43212111 & (4,2,1,1) & 87561234 & 43221112\\
\bottomrule
\end{array}
\]
In each row the second column satisfies the suffix condition.
The successive hook maps in \eqref{eq:composite} send the first input
to $87415236$ and fix the second. Applying $\phi_{(4,0)}$ gives the
displayed images, both standard tableau words of shape $\rho$.
The last column gives a semistandard tableau of the indicated shape
and content $(3,3,1,1)$, with rows weakly increasing and columns
strictly increasing upwards. All terms have nonnegative monomial coefficients. Hence
\[
 [q^0t^7x_1^3x_2^3x_3x_4]\mathcal B_\rho(X;q,t)\ge2.
\]

\appendix
\section{Partition folds through size eleven}\label{app:folds}

The target of a fold with $k\ge2$ is a nonhook partition. Conversely,
given a nonhook $\beta$, let $k$ be the last index with $\beta_k\ge2$.
Replacing $\beta_k$
by $\beta_k-1$ and appending a part $1$ gives the unique source
$\alpha$. Since exactly $n$ of the $p(n)$ partitions of $n$ are hooks,
there are $p(n)-n$ such folds.

Write $C_\rho$ for the number of $\rho$-classes and $M_\rho$ for their
maximum size. A bijection satisfying \eqref{eq:fold} induces a surjection
on classes and restricts to an injection on each class. Hence
$C_\alpha\ge C_\beta$ and $M_\alpha\le M_\beta$.

For a class $A$ define its support by $S(A)=\{\iDes(w):w\in A\}$. Let $U$ count the
$\alpha$-classes $A$ for which no $\beta$-class $B$ satisfies
$S(A)\subseteq S(B)$. A map satisfying \eqref{eq:fold} exists if and
only if $U=0$. Necessity follows by considering the image of each
class. If $U=0$, choose such a $B$ for each $A$ and send every word
in $A$ to any word in $B$ with the same inverse descent set. For a bijection,
the total multiplicity of each inverse descent set in the source classes
assigned to $B$ must equal its multiplicity in $B$.

\subsection*{Computation}
We computed the classes in two ways. In the first, we enumerate
$z=w^{-1}$ in lexicographic order and join $w$ to $D_i^\rho(w)$
whenever $z_i<\min(z_{i-1},z_{i+1})$. By \eqref{eq:moves}, at the
other endpoint $i$ follows both neighbors. Thus we visit each
nontrivial edge of color $i$ once, giving $n!/3$ edges per color.
A second pass collects the descent sets of $z$ in each component.

The second computation proceeds by recursion, starting with singleton
classes for $n<3$. For each
position $x$ of $n$, delete that position, retaining the induced
relation on the remaining positions. The components obtained
recursively are exactly those for the moves $D_i$ with $i\le n-2$
at fixed $x$. Contract each to a vertex weighted by its size.

To restore $D_{n-1}$, fix three positions for $n-2,n-1,n$ and a
component on the remaining positions. Each ordering of the three
letters determines a single contracted vertex, since every move on
the smaller letters lifts with the three letters fixed. Locate this
vertex by inserting $n-2,n-1,n$ in increasing order. Join the
vertices paired by \eqref{eq:moves}. Every such join comes from an
edge, and every missing edge occurs in this way. Summing the vertex
weights in each resulting component gives its size.

Within each component we record the support separately for each
position of the largest letter. If $n-1$ occupies position
$y$ in the shortened word, inserting $n$ at $x$ adds $n-1$ to the
inverse descent set exactly when $y\ge x$. All smaller indices are
unchanged. Taking unions over the constituent vertices gives the
support of each class. Both computations gave the same class counts,
maxima and values of $U$ for every fold.

\subsection*{Results}
The last three columns count folds satisfying the indicated conditions.
\begin{center}
\begin{tabular*}{.88\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
$n$ & Folds & $C_\alpha<C_\beta$ & $M_\alpha>M_\beta$ & $U>0$\\
\midrule
4 & 1 & 0 & 0 & 0\\
5 & 2 & 0 & 0 & 0\\
6 & 5 & 0 & 1 & 1\\
7 & 8 & 0 & 1 & 2\\
8 & 14 & 0 & 3 & 6\\
9 & 21 & 0 & 4 & 12\\
10 & 32 & 0 & 7 & 21\\
11 & 45 & 0 & 9 & 29\\
\midrule
Total & 128 & 0 & 25 & 71\\
\bottomrule
\end{tabular*}
\end{center}
All $25$ folds with $M_\alpha>M_\beta$ also have $U>0$.
For the fold $(4,1,1)\to(4,2)$ of Theorem~\ref{thm:fold}, we obtain
$C_\alpha=C_\beta=62$, $M_\alpha=47$, $M_\beta=37$ and $U=2$.

\end{document}